\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Almost everywhere monotone additive functions and Erd\H{o}s Problem 1122},
  pdfauthor={Qiyuan Gu}
}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\tr}{\phi_K}

\title{Almost everywhere monotone additive functions\\
and Erd\H{o}s Problem 1122}
\author{Qiyuan Gu}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $f$ be a real-valued additive function such that the set of integers
$n$ with $f(n+1)<f(n)$ has natural density zero. We prove that
$f(n)=c\log n$ for some constant $c\ge0$. This settles a conjecture of
Erd\H{o}s from 1946, recorded as Erd\H{o}s Problem~1122. The main step
is to show that $f$ is finitely distributed in the sense of Erd\H{o}s,
with no assumption on the size of $f$ at primes or prime powers. This
step combines Mangerel's theorem on averages of additive functions in
short intervals, Ruzsa's estimate for the variance of an additive
function, and Elliott's fourth-moment inequality. The theorem then
follows from results of Erd\H{o}s and Hildebrand. The deduction from the
cited results is formalized in Lean~4.
\end{abstract}

\section{Introduction}

Throughout, $\N=\{1,2,\ldots\}$. A function $f\colon\N\to\R$ is
\emph{additive} if $f(ab)=f(a)+f(b)$ whenever $(a,b)=1$.
Erd\H{o}s \cite{Erdos} proved that an additive function $f$ such that
$f(n+1)\ge f(n)$ for all $n$, or such that $f(n+1)-f(n)\to0$ as
$n\to\infty$, has the form $f(n)=c\log n$. He conjectured
\cite[p.~3]{Erdos} that in both statements a set of density zero may be
neglected:
\begin{enumerate}
\item[(i)] if $f(n+1)\ge f(n)$ for all $n$ outside a set of density zero,
then $f(n)=c\log n$;
\item[(ii)] if $f(n+1)-f(n)\to0$ as $n\to\infty$ through a set of density
one, then $f(n)=c\log n$.
\end{enumerate}
K\'atai \cite{Katai} and Wirsing \cite{Wirsing} proved that the
condition $X^{-1}\sum_{n\le X}|f(n+1)-f(n)|\to0$ implies $f=c\log$; see
also \cite[Chapter~11]{ElliottBook}. Hildebrand \cite{Hildebrand} proved
conjecture~(ii). Conjecture~(i) is Erd\H{o}s Problem~1122
\cite{Problem1122}, and is proved in this paper.

\begin{theorem}\label{thm:main}
Let $f\colon\N\to\R$ be additive. If
\[
 D_f(X):=\#\{n\le X:f(n+1)<f(n)\}=o(X),
\]
then there is a constant $c\ge0$ such that $f(n)=c\log n$ for every
$n\in\N$.
\end{theorem}

The hypothesis cannot be relaxed to $D_f(X)\le\varepsilon X$ for any
fixed $\varepsilon>0$. For a prime $p_0\ge1/\varepsilon$, the completely
additive function $f$ with $f(p_0)=p_0$ and $f(p)=\log p$ for all primes
$p\ne p_0$ is not a multiple of $\log$, and $f(n+1)<f(n)$ exactly when
$p_0\mid n$, so that $D_f(X)=\lfloor X/p_0\rfloor\le\varepsilon X$; see
\cite[Section~1.2.1]{Mangerel}.

The strongest earlier results towards conjecture~(i) are due to
Mangerel. He proved the conclusion of Theorem~\ref{thm:main} for
completely additive functions under the hypothesis
$D_f(X)\ll X/(\log X)^{2+\delta}$ for some $\delta>0$, together with a
condition limiting the contribution of very large values of $|f(p)|$
\cite[Corollary~1.7]{Mangerel}.
Under the hypothesis $D_f(X)=o(X)$ alone he proved
\cite[Theorem~1.9]{Mangerel} that
$f(n)=\lambda\log n-\eta+o(B(f,X))$ for all but $o(X)$ integers
$n\le X$, where $\lambda=\lambda(X)$ and $\eta=\eta(X)$ vary slowly and
$B(f,X)$ is defined in Section~\ref{sec:moments}. He singled out two
obstacles to a complete proof: the possible lack of sparseness of the
set of decreases beyond $D_f(X)=o(X)$, and the possibility of very
large values of $|f(p)|$. Both are handled here by truncation.

Following Erd\H{o}s \cite[p.~3]{Erdos}, we say that an additive function
$f$ is \emph{finitely distributed} if there are constants $d>0$ and
$R<\infty$ such that, for arbitrarily large $X$, at least $dX$ integers
$n\le X$ have $f(n)$ in a common interval of length $R$.
By Theorem~V of \cite{Erdos} and its converse
\cite[p.~3]{Erdos},\footnote{In the printed statement of Theorem~V the
series appears as $\sum_p(f'^{+}(p)/p)^2$; it is to be read as
$\sum_p(f'^{+}(p))^2/p$, as in the converse stated immediately after the
theorem. In the notation used here this is the series in
\eqref{eq:finitely-distributed}.}
$f$ is finitely distributed if and only if there is $c\in\R$ such that
\begin{equation}\label{eq:finitely-distributed}
 \sum_p\frac{\min\{(f(p)-c\log p)^2,1\}}p<\infty.
\end{equation}
The main step in the proof of Theorem~\ref{thm:main} is the following.

\begin{proposition}\label{prop:finitely-distributed}
Let $f\colon\N\to\R$ be additive. If $D_f(X)=o(X)$, then $f$ is finitely
distributed.
\end{proposition}

Theorem~\ref{thm:main} follows from
Proposition~\ref{prop:finitely-distributed} and Hildebrand's theorem
on the distribution of $f(n+1)-f(n)$ \cite[Theorem~1]{Hildebrand}.
Under \eqref{eq:finitely-distributed} the differences $f(n+1)-f(n)$
have a limiting distribution, and this distribution is symmetric. Since
the differences are nonnegative outside a set of density zero, the
limiting distribution is the point mass at the origin, and
conjecture~(ii), in the form proved by Hildebrand, gives $f=c\log$.

Proposition~\ref{prop:finitely-distributed} is proved by contradiction.
Suppose that $f$ is not finitely distributed, so that the series in
\eqref{eq:finitely-distributed} diverges for every $c$. Let $K>1$ and
$0<M<1/4$ be parameters. For each large $X$ we choose $s_X>0$ and
$c_X\in\R$ such that the
numbers $u_p=f(p)/s_X-c_X\log p$ satisfy
$\sum_{p\le X}\min\{u_p^2,1\}/p=M-o(1)$; here $s_X\to\infty$ and
$c_X\to0$ as $X\to\infty$ (Lemma~\ref{lem:normalization}). We compare
two functions on the integers $n\le X$:
the truncation $g_X$ at height $K$ of a translate of
$f(n)/s_X-c_X\log n$, and the strongly additive function $z_X$ whose
value at a prime $p\le X$ is the truncation of $u_p$ at height $K$. The
two functions differ by a constant up to a small error in mean square
(Lemma~\ref{lem:truncation}). A decrease of $f$ changes $g_X$ by at most
$2K$, so the hypothesis $D_f(X)=o(X)$ implies that $g_X$ has total
variation $o(X)$ on $[1,X]$, and hence that $g_X$ is close to its
averages over short intervals. By Mangerel's theorem
\cite[Theorem~1.1]{Mangerel}, an analogue for additive functions of the
theorem of Matom\"aki and Radziwi\l\l{} \cite{MR}, the averages of
$z_X$ over short intervals are close to a constant in mean; Elliott's
fourth-moment inequality \cite{Elliott} upgrades this to mean square
(Lemma~\ref{lem:short}). Together these give an upper bound
$O(M/K^2+M^2\log(2/M)+K^2M^2)$ for the variance of $z_X$. On the other
hand, Ruzsa's estimate \cite{Ruzsa} bounds this variance from below by
$c_0M-C_0K^2M^2$ with absolute constants $c_0,C_0>0$
(Lemma~\ref{lem:variance-lower}). If $K$ is large, and $M$ is then small
enough in terms of $K$, the two bounds are incompatible.

\subsection*{Notation}
The letters $p$ and $q$ denote primes. We write
\[
 \E_X F=\frac1X\sum_{n\le X}F(n),\qquad
 \mathcal A_H F(n)=\frac1H\sum_{j=0}^{H-1}F(n-j)\quad(n\ge H).
\]
A function $z\colon\N\to\R$ is \emph{strongly additive} if
$z(n)=\sum_{p\mid n}a_p$ for some real numbers $a_p$; for such $z$ we
put $\mu_z(X)=\sum_{p\le X}a_p/p$.
Implied constants are absolute unless a dependence is indicated by a
subscript. The parameters $K$ and $M$ of
Sections~\ref{sec:truncation} and~\ref{sec:proof} are fixed; the terms
$o(1)$ refer to $X\to\infty$ and may depend on $K$, $M$ and $f$.

\section{Moment estimates and short intervals}\label{sec:moments}

For an additive function $z$ and $X\ge2$, define
\[
 A(z,X)=\sum_{p^k\le X}\frac{z(p^k)}{p^k}\left(1-\frac1p\right),
 \qquad
 B(z,X)^2=\sum_{p^k\le X}\frac{|z(p^k)|^2}{p^k}.
\]
Ruzsa's estimate \cite{Ruzsa}, in the form recorded by Mangerel
\cite[Lemma~3.3]{Mangerel}, states that
\begin{equation}\label{eq:ruzsa}
 \E_X|z-A(z,X)|^2
 \asymp\inf_{b\in\R}\left(b^2+
       \sum_{p^k\le X}\frac{|z(p^k)-b\log(p^k)|^2}{p^k}\right)
\end{equation}
with absolute implied constants; we use it for all sufficiently large
$X$.
The Tur\'an--Kubilius inequality
$\E_X|z-A(z,X)|^2\ll B(z,X)^2$ holds for all $X\ge2$
\cite[Chapter~III.3]{Tenenbaum}.

Now let $z(n)=\sum_{p\mid n}a_p$ be strongly additive. Then
$B(z,X)^2\le2\sum_{p\le X}a_p^2/p$. Summing the geometric series gives
$A(z,X)-\mu_z(X)=-\sum_{p\le X}a_pp^{-k_p}$, where
$k_p=\min\{k\ge1:p^k>X\}$. Since $p^{k_p}>X$ and $\sum_{p\le X}p\le X^2$,
the Cauchy--Schwarz inequality gives
\begin{equation}\label{eq:mean-shift}
 |A(z,X)-\mu_z(X)|\le\frac1X\sum_{p\le X}|a_p|
 \le\left(\sum_{p\le X}\frac{a_p^2}p\right)^{1/2}.
\end{equation}
If $|a_p|\le L$ for all $p$, the middle term is at most
$L\pi(X)/X=o(1)$. Elliott's inequality \cite[Theorem~1]{Elliott} states
that, for every additive function $z$ and all $X\ge2$,
\[
 \E_X\Bigl|z-\sum_{p^k\le X}\frac{z(p^k)}{p^k}\Bigr|^4
 \ll B(z,X)^4+\sum_{p^k\le X}\frac{|z(p^k)|^4}{p^k}.
\]
For strongly additive $z$ the sum $\sum_{p^k\le X}z(p^k)p^{-k}$ differs
from $\mu_z(X)$ by at most
$\sum_{p\le X}|a_p|/(p^2-p)\ll(\sum_{p\le X}a_p^2/p)^{1/2}$.
Hence
\begin{equation}\label{eq:fourth}
 \E_X|z-\mu_z(X)|^4
 \ll \left(\sum_{p\le X}\frac{a_p^2}{p}\right)^2
       +\sum_{p\le X}\frac{a_p^4}{p},\qquad X\ge2.
\end{equation}
In particular, if $|a_p|\le L$ for all $p$ and
$\sum_{p\le X}a_p^2/p\le V$, then the Tur\'an--Kubilius inequality,
\eqref{eq:mean-shift} and \eqref{eq:fourth} give
\begin{equation}\label{eq:bounded-moments}
 \E_X|z-\mu_z(X)|^2\ll V,\qquad
 \E_X|z-\mu_z(X)|^4\ll V^2+L^2V.
\end{equation}

\begin{lemma}\label{lem:short}
Let $L,V<\infty$ be fixed. For each $X$ let $z_X$ be a strongly additive
function such that
\[
 |z_X(p)|\le L\ \text{ for all }p,\qquad
 \sum_{p\le X}\frac{z_X(p)^2}{p}\le V.
\]
Then
\begin{equation}\label{eq:short-limit}
 \lim_{H\to\infty}\limsup_{X\to\infty}
 \frac1X\sum_{H\le n\le X}
 |\mathcal A_Hz_X(n)-\mu_{z_X}(X)|^2=0,
\end{equation}
where $H$ runs through the positive integers.
\end{lemma}

\begin{proof}
Let $H\ge10$ be an integer and let $100H\le Y\le X$. Put
\[
 d_Y=\frac2Y\sum_{Y/2<n\le Y}z_X(n),\qquad
 F_Y(n)=\mathcal A_Hz_X(n)-d_Y.
\]
Since $B(z_X,Y)^2\le2V$, Mangerel's theorem
\cite[Theorem~1.1]{Mangerel} gives
\begin{equation}\label{eq:mangerel}
 \frac2Y\sum_{Y/2<n\le Y}|F_Y(n)|
 \ll\left(\sqrt{\frac{\log\log H}{\log H}}
                +(\log Y)^{-1/800}\right)\sqrt{2V}.
\end{equation}
The implied constant is absolute, so the dependence of $z_X$ on $X$
is immaterial. Counting the multiples of each prime in $(Y/2,Y]$ gives
\begin{equation}\label{eq:dyadic-mean}
 d_Y-\mu_{z_X}(Y)
 =\sum_{p\le Y}z_X(p)
 \left(\frac2Y\left(\left\lfloor\frac Yp\right\rfloor
       -\left\lfloor\frac Y{2p}\right\rfloor\right)-\frac1p\right)
 =O\left(\frac{L\pi(Y)}Y\right).
\end{equation}
Next we show that
\begin{equation}\label{eq:fourth-short}
 \frac2Y\sum_{Y/2<n\le Y}|F_Y(n)|^4
 \ll V^2+L^2V+O_L((\log Y)^{-4}).
\end{equation}
Write $\mu=\mu_{z_X}(Y)$. By Jensen's inequality,
\[
 |\mathcal A_H(z_X-\mu)(n)|^4
 \le \mathcal A_H(|z_X-\mu|^4)(n).
\]
For $Y/2<n\le Y$ and $0\le j<H$ the integer $n-j$ lies in $[1,Y]$, and
each integer in $[1,Y]$ arises from at most $H$ such pairs $(n,j)$.
Hence \eqref{eq:bounded-moments}, applied at $Y$, gives
\[
 \frac2Y\sum_{Y/2<n\le Y}|\mathcal A_Hz_X(n)-\mu|^4
 \le2\,\E_Y|z_X-\mu|^4\ll V^2+L^2V,
\]
and \eqref{eq:fourth-short} follows from \eqref{eq:dyadic-mean}.
By H\"older's inequality,
\[
 \frac2Y\sum_{Y/2<n\le Y}|F_Y(n)|^2
 \le\left(\frac2Y\sum_{Y/2<n\le Y}|F_Y(n)|\right)^{2/3}
       \left(\frac2Y\sum_{Y/2<n\le Y}|F_Y(n)|^4\right)^{1/3}.
\]
With \eqref{eq:mangerel} and \eqref{eq:fourth-short} this yields
\[
 \frac2Y\sum_{Y/2<n\le Y}|F_Y(n)|^2
 \ll_{L,V}\left(\sqrt{\frac{\log\log H}{\log H}}
                +(\log Y)^{-1/800}\right)^{2/3}.
\]

Now fix an integer $r\ge1$ and put $\eta=2^{-r}$. The intervals
$(Y/2,Y]$ with $Y=2^{-i}X$, $0\le i<r$, cover $(\eta X,X]$. For each of
these $Y$, \eqref{eq:dyadic-mean} and Mertens's theorem give
\[
 |d_Y-\mu_{z_X}(X)|
 \le|d_Y-\mu_{z_X}(Y)|+L\sum_{Y<p\le X}\frac1p=o(1)
 \qquad(X\to\infty).
\]
Therefore
\[
 \limsup_{X\to\infty}\frac1X\sum_{\eta X<n\le X}
 |\mathcal A_Hz_X(n)-\mu_{z_X}(X)|^2
 \ll_{L,V}\left(\frac{\log\log H}{\log H}\right)^{1/3}.
\]
For the remaining range, the Cauchy--Schwarz inequality, Jensen's
inequality and \eqref{eq:bounded-moments}, applied at $X$, give
\[
 \frac1X\sum_{H\le n\le\eta X}|\mathcal A_Hz_X(n)-\mu_{z_X}(X)|^2
 \le\eta^{1/2}\bigl(\E_X|z_X-\mu_{z_X}(X)|^4\bigr)^{1/2}
 \ll_{L,V}\eta^{1/2}.
\]
Letting $X\to\infty$, then $H\to\infty$, and finally $\eta\to0$, we
obtain \eqref{eq:short-limit}.
\end{proof}

\section{A sum over primes}

\begin{lemma}\label{lem:prime-sum}
Let $0<M<1/4$, and let $\mathcal T$ be a set of primes $p\le X$ such
that $\sum_{p\in\mathcal T}1/p\le M$. Then
\begin{equation}\label{eq:prime-sum}
 \sum_{p\in\mathcal T}\frac1p
       \sum_{X/p<q\le X}\frac1q
 \ll M\log(2/M)+o(1),
\end{equation}
where the term $o(1)$ tends to zero as $X\to\infty$ for fixed $M$,
uniformly in $\mathcal T$.
\end{lemma}

\begin{proof}
We use Mertens's theorems and Chebyshev's bound $\pi(t)\ll t/\log t$
\cite[Chapter~I.1]{Tenenbaum}. If $p\le X^{1-M}$, then $X/p\ge X^M$ and
the inner sum is at most $\sum_{X^M<q\le X}1/q=\log(1/M)+o(1)$. These
primes contribute at most $M\log(1/M)+o(1)$ to \eqref{eq:prime-sum}.

For the primes $p>X^{1-M}$ we drop the condition $p\in\mathcal T$.
The pairs $(p,q)$ with $q>X^M$ contribute at most
\[
 \left(\sum_{X^{1-M}<p\le X}\frac1p\right)
 \left(\sum_{X^M<q\le X}\frac1q\right)
 \ll M\log(2/M)+o(1).
\]
If $q\le X^M$, the condition $X/p<q$ means $p>X/q$, and partial
summation gives, uniformly for $2\le q\le X^M$,
\[
 \sum_{X/q<p\le X}\frac1p\ll\frac{\log q}{\log X}.
\]
The pairs with $q\le X^M$ therefore contribute
$\ll(\log X)^{-1}\sum_{q\le X^M}(\log q)/q\ll M+o(1)$.
This proves \eqref{eq:prime-sum}.
\end{proof}

\section{Normalization}\label{sec:normalization}

In Sections~\ref{sec:normalization}--\ref{sec:truncation}, $f$ is an
additive function which is not finitely distributed. For $s>0$ define
\begin{equation}\label{eq:W}
 W_X(s)=\min_{c\in\R}
 \left\{c^2+\sum_{p\le X}
       \frac{\min\{(f(p)/s-c\log p)^2,1\}}p\right\}.
\end{equation}

\begin{lemma}\label{lem:normalization}
Let $M>0$ be fixed. For all sufficiently large $X$ there is $s_X>0$
such that $W_X(s_X)=M$. For any such $s_X$, and any $c_X$ at which the
minimum in \eqref{eq:W} with $s=s_X$ is attained, we have
$s_X\to\infty$ and $c_X\to0$ as $X\to\infty$. Moreover, the numbers
$u_p=f(p)/s_X-c_X\log p$, $p\le X$, satisfy $|u_p|\ne1$ and
\begin{align}
 \sum_{p\le X}\frac{\min\{u_p^2,1\}}p
 &=M-c_X^2=M-o(1),\label{eq:normalized-sum}\\
 \sum_{\substack{p\le X\\|u_p|<1}}
       \frac{u_p\log p}{p}&=c_X.\label{eq:minimum-condition}
\end{align}
\end{lemma}

\begin{proof}
The expression in braces in \eqref{eq:W} is continuous in $c$ and
tends to infinity as $|c|\to\infty$, so the minimum is attained. On
comparing with $c=0$, we see that it is attained only at points with
$c^2\le\sum_{p\le X}1/p$. Thus the minimum may be taken over a compact
interval which does not depend on $s$, and $W_X$ is continuous on
$(0,\infty)$. On writing $\lambda=sc$, the expression in braces becomes
\[
 \frac{\lambda^2}{s^2}
 +\sum_{p\le X}\frac{\min\{(f(p)-\lambda\log p)^2/s^2,1\}}p.
\]
Hence $W_X(s)$ is nonincreasing in $s$, and $W_X(s)\to0$ as
$s\to\infty$ for fixed $X$.

We claim that $W_X(s)\to\infty$ as $X\to\infty$ for each fixed $s>0$.
Since $W_X(s)$ is nondecreasing in $X$, we would otherwise have
$W_X(s)\le W$ for all $X$ and some $W<\infty$, attained at points $c$
with $c^2\le W$. Along a sequence of $X$ on which these points converge
to a limit $c$, Fatou's lemma gives
\[
 \sum_p\frac{\min\{(f(p)/s-c\log p)^2,1\}}p\le W.
\]
Since $\min\{t^2,1\}\le\max\{s^2,1\}\min\{t^2/s^2,1\}$ for real $t$,
the series \eqref{eq:finitely-distributed} then converges with $cs$ in
place of $c$, and $f$ is finitely distributed, contrary to our
assumption.

By the claim, $W_X(1)>M$ for all sufficiently large $X$, and then the
continuity of $W_X$ gives $s_X>1$ with $W_X(s_X)=M$. If $s_0>0$ is
fixed, then $W_X(s_0)>M$ for all large $X$, and so $s_X>s_0$ by
monotonicity. Hence $s_X\to\infty$. Also $c_X^2\le W_X(s_X)=M$. If $c_X$
tended to a number $c\ne0$ along some sequence of $X$, then
$u_p\to-c\log p$ along this sequence for each fixed $p$, and Fatou's
lemma would give
\[
 \sum_p\frac{\min\{(c\log p)^2,1\}}p\le M,
\]
which is false, since the series diverges. Thus $c_X\to0$, and
\eqref{eq:normalized-sum} follows.

Let $G(c)$ denote the expression in braces in \eqref{eq:W} with
$s=s_X$. For a set $J$ of primes $p\le X$, the quadratic polynomial
\[
 Q_J(c)=c^2+\sum_{p\in J}\frac{(f(p)/s_X-c\log p)^2}{p}
             +\sum_{\substack{p\le X\\p\notin J}}\frac1p
\]
satisfies $Q_J\ge G$. Take $J=\{p\le X:|u_p|<1\}$. Then
$Q_J(c_X)=G(c_X)$, so $c_X$ is a minimum point of $Q_J$, and the
equation $Q_J'(c_X)=0$ is \eqref{eq:minimum-condition}. If $|u_p|=1$ for
some $p\le X$, then also $Q_{J\cup\{p\}}(c_X)=G(c_X)$, so that
$Q_{J\cup\{p\}}'(c_X)=0$. This contradicts
\[
 Q_{J\cup\{p\}}'(c_X)-Q_J'(c_X)
 =-\frac{2u_p\log p}{p}\ne0.\qedhere
\]
\end{proof}

\section{Truncation}\label{sec:truncation}

Fix $K>1$ and $0<M<1/4$, and let $s_X$, $c_X$ and $u_p$ be as in
Lemma~\ref{lem:normalization}. We put $u_p=0$ for $p>X$. All the
quantities defined below depend on $X$. Let
$\tr(t)=\max\{-K,\min\{t,K\}\}$ and set
\begin{align*}
 \mathcal T&=\{p\le X:|u_p|>1\},&
 S_0(n)&=\sum_{\substack{p\mid n\\p\notin\mathcal T}}u_p,\\
 a_X&=\sum_{\substack{p\le X\\p\notin\mathcal T}}\frac{u_p}{p},&
 S(n)&=S_0(n)-a_X.
\end{align*}
Define
\begin{equation}\label{eq:g-and-Z}
 \begin{split}
 z_X(n)&=\sum_{p\mid n}\tr(u_p),\qquad Z(n)=z_X(n)-a_X,\\
 g_X(n)&=\tr\left(\frac{f(n)}{s_X}-c_X\log n-a_X\right).
 \end{split}
\end{equation}
Thus $g_X$ is the truncation of a translate of the additive function
$f/s_X-c_X\log$, and $z_X$ is the strongly additive function whose
values at the primes $p\le X$ are the truncations of the values $u_p$
of that function.

\begin{lemma}\label{lem:truncation}
There is an absolute constant $C$ such that
\begin{equation}\label{eq:truncation-bound}
 \limsup_{X\to\infty}\E_X|g_X-Z|^2
 \le C\left(\frac M{K^2}+M^2\log(2/M)+K^2M^2\right).
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:normalized-sum} we have $\sum_{p\notin\mathcal T}u_p^2/p\le M$ and
$\sum_{p\in\mathcal T}1/p\le M$. Since $a_X=\mu_{S_0}(X)$ and
$|u_p|<1$ for $p\notin\mathcal T$, \eqref{eq:bounded-moments} gives
\begin{equation}\label{eq:S-fourth}
 \E_X S^4\ll M+M^2.
\end{equation}
Put $\omega_{\mathcal T}(n)=\#\{p\in\mathcal T:p\mid n\}$. Counting
the multiples of $pq$ gives
\begin{equation}\label{eq:pair-count}
 \E_X\omega_{\mathcal T}(\omega_{\mathcal T}-1)
 =\sum_{\substack{p,q\in\mathcal T\\p\ne q}}
       \frac1X\left\lfloor\frac X{pq}\right\rfloor
 \le M^2.
\end{equation}
We next show that
\begin{equation}\label{eq:mixed-moment}
 \E_X\bigl(S^2\ind_{\omega_{\mathcal T}\ge1}\bigr)
 \ll M^2\log(2/M)+o(1).
\end{equation}
Let $p\in\mathcal T$ and $y=X/p$. Since $S_0(pm)=S_0(m)$ for every $m$,
\[
 \E_X\bigl(S^2\ind_{p\mid n}\bigr)
 =\frac1p\cdot\frac1y\sum_{m\le y}|S_0(m)-a_X|^2
 \ll\frac1p\left(M+|a_X-\mu_{S_0}(y)|^2\right).
\]
For $y\ge2$ this follows from \eqref{eq:bounded-moments}, applied at
$y$, and for $1\le y<2$ from $S_0(1)=\mu_{S_0}(y)=0$. By the
Cauchy--Schwarz inequality,
\[
 |a_X-\mu_{S_0}(X/p)|^2
 \le M\sum_{X/p<q\le X}\frac1q.
\]
Since $\ind_{\omega_{\mathcal T}\ge1}\le\sum_{p\in\mathcal T}\ind_{p\mid n}$,
Lemma~\ref{lem:prime-sum} gives
\begin{align*}
 \E_X\bigl(S^2\ind_{\omega_{\mathcal T}\ge1}\bigr)
 &\ll M\sum_{p\in\mathcal T}\frac1p
 +M\sum_{p\in\mathcal T}\frac1p
       \sum_{X/p<q\le X}\frac1q\\
 &\ll M^2+M^2\log(2/M)+o(1),
\end{align*}
which proves \eqref{eq:mixed-moment}.

Set
\[
 g_X^*(n)=\tr\left(S(n)+
                  \sum_{\substack{p\mid n\\p\in\mathcal T}}u_p\right),
\]
and note that $Z(n)=S(n)+\sum_{p\mid n,\,p\in\mathcal T}\tr(u_p)$.
If $\omega_{\mathcal T}(n)=0$, then $g_X^*(n)-Z(n)=\tr(S(n))-S(n)$,
which vanishes if $|S(n)|\le K$ and has absolute value at most $|S(n)|$
otherwise; these $n$ contribute at most $\E_XS^4/K^2$ to
$\E_X|g_X^*-Z|^2$. If $\omega_{\mathcal T}(n)=1$ and $p$ is the prime
in $\mathcal T$ dividing $n$, then, since $\tr$ is $1$-Lipschitz,
\[
 |g_X^*(n)-Z(n)|=|\tr(S(n)+u_p)-S(n)-\tr(u_p)|\le2|S(n)|.
\]
If $\omega_{\mathcal T}(n)\ge2$, then
\[
 |g_X^*(n)-Z(n)|\le |S(n)|+K(\omega_{\mathcal T}(n)+1)
 \le |S(n)|+\frac32K\omega_{\mathcal T}(n),
\]
and hence
\[
 |g_X^*(n)-Z(n)|^2\le 2S(n)^2+
 9K^2\omega_{\mathcal T}(n)(\omega_{\mathcal T}(n)-1).
\]
By \eqref{eq:S-fourth}, \eqref{eq:pair-count} and
\eqref{eq:mixed-moment},
\begin{equation}\label{eq:strongly-additive-part}
 \E_X|g_X^*-Z|^2
 \ll\frac M{K^2}+M^2\log(2/M)+K^2M^2+o(1).
\end{equation}

It remains to compare $g_X$ with $g_X^*$. For $n\le X$ the arguments of
$\tr$ in the definitions of $g_X(n)$ and $g_X^*(n)$ differ by
\[
 \sum_{\substack{p^k\Vert n\\k\ge2}}
 \left(\frac{f(p^k)-f(p)}{s_X}-c_X(k-1)\log p\right).
\]
Each term tends to zero as $X\to\infty$ for a fixed prime power $p^k$.
Let $\varepsilon>0$. Since $\sum_p\sum_{k\ge2}p^{-k}<\infty$, there is a
finite set $\mathcal F$ of prime powers $p^k$ with $k\ge2$ such that
$\sum_{p^k\notin\mathcal F,\,k\ge2}p^{-k}<\varepsilon$. The proportion of
$n\le X$ divisible by some $p^k\notin\mathcal F$ with $k\ge2$ is then
less than $\varepsilon$. For all other $n\le X$ the sum above runs over
prime powers in $\mathcal F$ and tends to zero uniformly in $n$. Since
$\tr$ is $1$-Lipschitz and $|g_X|,|g_X^*|\le K$, we obtain
\[
 \limsup_{X\to\infty}\E_X|g_X-g_X^*|^2\le4K^2\varepsilon.
\]
As $\varepsilon$ is arbitrary, $\E_X|g_X-g_X^*|^2=o(1)$, and
\eqref{eq:truncation-bound} follows from
\eqref{eq:strongly-additive-part}.
\end{proof}

\begin{lemma}\label{lem:variance-lower}
There are absolute constants $c_0,C_0>0$ such that
\begin{equation}\label{eq:variance-lower}
 \liminf_{X\to\infty}\E_X|z_X-\mu_{z_X}(X)|^2
 \ge c_0M-C_0K^2M^2.
\end{equation}
\end{lemma}

\begin{proof}
Write $v_p=\tr(u_p)$. Since $K>1$, we have
$\min\{u_p^2,1\}\le v_p^2\le K^2\min\{u_p^2,1\}$, and \eqref{eq:normalized-sum}
gives
\begin{equation}\label{eq:truncated-sum}
 M-o(1)\le\sum_{p\le X}\frac{v_p^2}{p}\le K^2M.
\end{equation}
Since $v_p=u_p$ for $p\notin\mathcal T$ and $|v_p|\le K$ for
$p\in\mathcal T$, \eqref{eq:minimum-condition} gives
\begin{equation}\label{eq:log-sum}
 \left|\sum_{p\le X}\frac{v_p\log p}{p}\right|
 \le |c_X|+KM\log X.
\end{equation}
By Mertens's theorem and partial summation,
$\sum_{p\le X}(\log p)^2/p\sim\tfrac12(\log X)^2$. Hence
\begin{align}
 \inf_{b\in\R}\sum_{p\le X}\frac{(v_p-b\log p)^2}{p}
 &=\sum_{p\le X}\frac{v_p^2}{p}
   -\frac{\bigl(\sum_{p\le X}v_p\log p/p\bigr)^2}
          {\sum_{p\le X}(\log p)^2/p}\notag\\
 &\ge M-C K^2M^2-o(1)\label{eq:projection}
\end{align}
for an absolute constant $C$. The right-hand side of \eqref{eq:ruzsa},
with $z=z_X$, is at least the left-hand side of \eqref{eq:projection},
so that $\E_X|z_X-A(z_X,X)|^2\gg M-CK^2M^2-o(1)$. By
\eqref{eq:mean-shift} we have
$|A(z_X,X)-\mu_{z_X}(X)|\le K\pi(X)/X=o(1)$, and by
\eqref{eq:bounded-moments} and \eqref{eq:truncated-sum} the second
moments $\E_X|z_X-\mu_{z_X}(X)|^2$ are bounded. Replacing $A(z_X,X)$ by
$\mu_{z_X}(X)$ therefore changes the second moment by $o(1)$, and
\eqref{eq:variance-lower} follows.
\end{proof}

\section{Proofs of Proposition~\ref{prop:finitely-distributed} and
Theorem~\ref{thm:main}}\label{sec:proof}

\begin{proof}[Proof of Proposition~\ref{prop:finitely-distributed}]
Suppose that $D_f(X)=o(X)$ and that $f$ is not finitely distributed.
Let $K>1$ and $0<M<1/4$, and let $g_X$, $z_X$ and $Z$ be as in
\eqref{eq:g-and-Z}. Write $t_+=\max\{t,0\}$. If $f(n+1)\ge f(n)$, then,
since $\tr$ is nondecreasing and $1$-Lipschitz,
$(g_X(n)-g_X(n+1))_+\le|c_X|\log(1+1/n)$. If $f(n+1)<f(n)$, then
$(g_X(n)-g_X(n+1))_+\le2K$. Since $|g_X|\le K$ and
$|t|=-t+2t_+$, summing over $n<X$ gives
\begin{equation}\label{eq:variation}
 \sum_{n<X}|g_X(n+1)-g_X(n)|
 \le2K+4KD_f(X)+2|c_X|\log(2X)=o(X).
\end{equation}
For fixed $H$ and $H\le n\le X$, each difference $g_X(n)-g_X(n-j)$ with
$0\le j<H$ is bounded in absolute value by $2K$ and by
$\sum_{n-H<m<n}|g_X(m+1)-g_X(m)|$. Hence \eqref{eq:variation} yields
\begin{equation}\label{eq:g-short}
 \frac1X\sum_{H\le n\le X}|g_X(n)-\mathcal A_H g_X(n)|^2
 \le\frac{2KH}X\sum_{n<X}|g_X(n+1)-g_X(n)|\longrightarrow0.
\end{equation}

Let $m_X=\mu_{z_X}(X)-a_X$, so that $Z-m_X=z_X-\mu_{z_X}(X)$. For
$n\ge H$,
\begin{equation}\label{eq:four-terms}
 Z-m_X=(Z-g_X)+(g_X-\mathcal A_H g_X)
            +\mathcal A_H(g_X-Z)+(\mathcal A_H Z-m_X),
\end{equation}
and the square of the left-hand side is at most four times the sum of
the squares of the four terms on the right. By Jensen's inequality,
\[
 \frac1X\sum_{H\le n\le X}|\mathcal A_H(g_X-Z)(n)|^2
 \le\E_X|g_X-Z|^2.
\]
By \eqref{eq:truncated-sum}, Lemma~\ref{lem:short} applies to $z_X$
with $L=K$ and $V=K^2M$, and
$\mathcal A_HZ-m_X=\mathcal A_Hz_X-\mu_{z_X}(X)$. The integers $n<H$
contribute $o(1)$ to $\E_X|z_X-\mu_{z_X}(X)|^2$, by
\eqref{eq:bounded-moments} and the Cauchy--Schwarz inequality. Letting
$X\to\infty$ and then $H\to\infty$ in \eqref{eq:four-terms}, and using
\eqref{eq:g-short} and Lemma~\ref{lem:truncation}, we obtain
\begin{align}
 \limsup_{X\to\infty}\E_X|z_X-\mu_{z_X}(X)|^2
 &\le8\limsup_{X\to\infty}\E_X|g_X-Z|^2\notag\\
 &\le C_1\left(\frac M{K^2}+M^2\log(2/M)+K^2M^2\right)
       \label{eq:variance-upper}
\end{align}
for an absolute constant $C_1$.

Let $c_0$ and $C_0$ be the constants of
Lemma~\ref{lem:variance-lower}. Choose $K>1$ so large that
$C_1/K^2<c_0/4$, and then $0<M<1/4$ so small that
\[
 C_1M\log(2/M)+(C_1+C_0)K^2M<c_0/4.
\]
Then the right-hand side of \eqref{eq:variance-upper} is less than
$c_0M/2-C_0K^2M^2$, which contradicts \eqref{eq:variance-lower}. Hence
$f$ is finitely distributed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Proposition~\ref{prop:finitely-distributed} and Theorem~V of
\cite{Erdos}, there is $c\in\R$ for which
\eqref{eq:finitely-distributed} holds. This is condition~(1.3) of
\cite{Hildebrand} for the function $f-c\log$. By
\cite[Theorem~1]{Hildebrand}, the differences $f(n+1)-f(n)$ have a
limiting distribution, and its characteristic function is the product
\cite[(1.4)]{Hildebrand}, all of whose factors are real. The limiting
distribution is therefore symmetric. For every $t<0$ we have
$\#\{n\le X:f(n+1)-f(n)\le t\}\le D_f(X)=o(X)$, so the limiting
distribution assigns no mass to $(-\infty,0)$. By symmetry it is the
point mass at the origin. Hence, for every $\varepsilon>0$, the set of
$n$ with $|f(n+1)-f(n)|>\varepsilon$ has density zero, and a standard
diagonal argument gives a set of density one along which
$f(n+1)-f(n)\to0$. By the Corollary in \cite[p.~258]{Hildebrand},
there is $c'\in\R$ such that $f(n)=c'\log n$ for all $n$. If $c'$ were
negative, $f$ would decrease at every integer; so $c'\ge0$.
\end{proof}

\section*{Formalization}

A Lean~4 formalization of the proof of Theorem~\ref{thm:main}, built on
Mathlib, is available at
\url{https://doi.org/10.5281/zenodo.22652136}.
Its main theorem, \path{Erdos1122.Statements.main_of_cited}, derives
Theorem~\ref{thm:main} from four hypotheses: Mangerel's theorem
\cite[Theorem~1.1]{Mangerel}, Ruzsa's estimate \eqref{eq:ruzsa},
Theorem~V of \cite{Erdos} with its converse, and Theorem~1 and the
Corollary of \cite{Hildebrand}. The formalization proves the
fourth-moment bound \eqref{eq:fourth} and the estimates for sums over
primes directly, and derives the second-moment bound in
\eqref{eq:bounded-moments} from the upper bound in \eqref{eq:ruzsa}; it
therefore does not rely on \cite{Elliott} or \cite{Tenenbaum}. In the
Lean sources the property of being finitely distributed is called
\path{FiniteConcentration}.

\section*{Use of generative AI}

GPT-6 Astra proposed the proof, drafted the manuscript, and generated
the Lean formalization.
The author completed the final manuscript and takes full responsibility
for the content.

\end{document}